\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Dtr}{\E_{\mathrm{tr}}}
\newcommand{\Dax}{\E_{\mathrm{ax}}}

\title{Directional disorder correlations and winding coefficients\\of the Ising model on a finite cylinder}
\author{Aleksandr Gaifi\\\small ORCID 0009-0005-1975-9900}
\date{25 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We compare two kinds of correlated $\pm$ bond disorder on a finite Ising cylinder: segments of $b$ bonds with Markov correlation $\rho$, laid either along the periodic direction or across it, with the same one-bond mean $m$ and the same expected number of copying trials. For the high-temperature expansion of the free-energy difference between periodic and antiperiodic boundary conditions we show that the first two nonzero coefficients of the expected difference are strictly larger when the segments run along the periodic direction than when they run across it, for every $\rho>0$ and $0<m<1$. For the third coefficient we give the exact first-order term in $\rho$. It is $2\rho(1-m^2)m^L(Am^2-B)$ with explicit $A>B>0$, so its sign changes at $m^2=B/A$; at fixed aspect ratio the corresponding disorder density tends to $1/2$ as $L^{-3/2}$. For four geometries we certify by exact computer algebra that the two interior sign changes of the third coefficient merge and disappear at a critical value of $\rho$. All statements concern finite lattices and Taylor coefficients; no thermodynamic phase transition is claimed.
\end{abstract}

\section*{Introduction}
The difference between the free energies with periodic and antiperiodic boundary conditions is a standard probe of order in the Ising model; for the clean cylinder see \cite{G}. With quenched randomness, the effect of disorder depends on its spatial correlations \cite{H,WH}, an extreme case being disorder constant along one direction, as in the McCoy--Wu model \cite{MW}. We ask a finite-size question: with the one-bond mean and the number of copying trials fixed, does it matter whether correlated bond segments run along or across the winding direction? Theorem~\ref{first} answers this for the first two coefficients of the high-temperature expansion, for every correlation strength. Theorem~\ref{third} and a computer-assisted statement show that the third coefficient behaves differently: its sign can depend on the disorder density.

\section{Model}
Consider a cylinder with $H$ rows of spins and circumference $L$: periodic horizontal bonds, free vertical boundaries. Bond couplings are $Kx$ on horizontal and $Ky$ on vertical bonds with signs $x,y=\pm1$; put $t=\tanh K$. Let $Z_{\mathrm P}$ be the partition function, $Z_{\mathrm{AP}}$ the one with all horizontal bonds across one fixed column flipped, and $D(t)=\log Z_{\mathrm P}-\log Z_{\mathrm{AP}}$.

The horizontal signs form an array with $h=H$ rows and $L$ columns, the vertical signs an independent array with $h=H-1$ rows and $L$ columns; columns are cyclic, rows are not. Let $b\ge2$, let $L\ge4$ be even and divisible by $b$, and $H\ge\max(8,2b)$. In each array first draw independent signs with mean $m\in(0,1)$. Then:
\begin{itemize}
\item \emph{transverse mode} (``tr''): each cyclic row gets an independent uniform phase in $\{0,\dots,b-1\}$ and is cut into $L/b$ segments of length $b$;
\item \emph{axial mode} (``ax''): each column gets an independent uniform phase and is cut into complete segments of length $b$, incomplete end pieces being discarded.
\end{itemize}
In both modes $N=L\lfloor (h-b+1)/b\rfloor$ segments are chosen uniformly without replacement, and along each chosen segment every sign after the first is, independently with probability $\rho\in(0,1]$, replaced by the (new) value of its predecessor. Both modes keep the one-bond mean $m$. Write $\Dtr,\Dax$ for disorder averages, $a_j$ for the coefficient of $t^j$ in $D$, and $\Delta_j=\Dtr a_j-\Dax a_j$.

\section{Expansion}
The high-temperature expansion writes $Z_{\mathrm P}$ and $Z_{\mathrm{AP}}$, up to a common factor, as $E\pm O$, where $E$ and $O$ sum $w(G)t^{|G|}$ over even subgraphs $G$ of even and odd winding, and $w(G)$ is the product of the signs on $G$. Hence $D=2(O/E+(O/E)^3/3+\dots)$. Odd winding means an odd number of horizontal edges in every column, so $O=O(t^L)$, the cube term starts at $t^{3L}$, and the lattice is bipartite. Consequently $a_L=2O_L$, $a_{L+2}=2O_{L+2}$ and, the only even subgraphs with four edges and even winding being plaquettes, $a_{L+4}=2(O_{L+4}-O_LE_4)$.

\section{The first two coefficients}
\begin{theorem}\label{first}
$\Delta_L>0$ and $\Delta_{L+2}>0$. Hence $\Dtr D(t)>\Dax D(t)$ for all sufficiently small $t>0$ (depending on the geometry and parameters).
\end{theorem}
\begin{proof}
$O_L$ is the sum of the $H$ horizontal rings. In the axial mode the $L$ bonds of a ring lie in different columns, so $\Dax w=m^L$. In the transverse mode a chosen segment contributes $f_b=\E[s_1\cdots s_b]$ and an unchosen one $m^b$. Conditioning on the copying decisions, the product splits into independent clusters of equal signs; a cluster of $q$ marked bonds contributes $1$ or $m$, hence at least $m^q$, strictly if $q\ge2$. So $f_b>m^b$, and a given row contains a chosen segment with positive probability, giving $\Dtr w>m^L$.

A subgraph in $O_{L+2}$ has one horizontal edge in each column and two vertical edges between the same two rows in distinct columns (the other distributions of edges violate the column parity or the degree condition); there are $(H-1)L(L-1)$ of them. In the axial mode all horizontal bonds lie in distinct columns, as do the two vertical ones, so $\Dax w=m^{L+2}$. In the transverse mode the cluster argument gives $\Dtr w\ge m^{L+2}$, with strict inequality for two adjacent vertical bonds, which lie in a common chosen segment with positive probability since $H\ge 2b$.
\end{proof}

\section{The third coefficient}
\subsection{Reduction to walks}
A pair (ring, plaquette) in $O_LE_4$ is either vertex-disjoint, and then $w(\text{ring})w(\text{plaquette})$ is cancelled by the term of $O_{L+4}$ for their union, or they share exactly one edge, and then the product equals $w$ of their symmetric difference (a ring with a bump of width one; there are $2(H-1)L$ of these, with $L+2$ edges). A member of $O_{L+4}$ with $L+2$ horizontal edges has three of them in one column and one in each other; counting the two remaining vertical edges shows that it is a ring plus a disjoint plaquette. Therefore
\[
\tfrac12 a_{L+4}=\sum_{W}w(W)-\sum_{\beta}w(\beta),
\]
where $\beta$ runs over the bumps and $W$ over the subgraphs with exactly one horizontal edge in each column and four vertical edges. Such a $W$ is a cyclic height walk with total variation four: its height increments, up to position, are $\{2,-2\}$, $\{2,-1,-1\}$, $\{-2,1,1\}$ or $\{1,1,-1,-1\}$.

\subsection{First order in the correlation}
Let
\[
X=\frac{(b-1)\lfloor (H-b+1)/b\rfloor}{H},\qquad Y=\frac{(b-1)\lfloor (H-b)/b\rfloor}{H-1},
\]
and, with $\binom{n}{k}=0$ for $k>n$,
\begin{align*}
T&=2\tbinom L2(L-2)(H-2)+6\tbinom L3(L-3)(H-2)+\tbinom L4(L-4)\,[2(H-1)+4(H-2)],\\
U&=L\,\big[4(H-2)+4(L-2)(H-2)+\tbinom{L-2}{2}(2(H-1)+2(H-2))\big],\\
V&=\big[4\tbinom L2+6\tbinom L3\big](H-1),\\
A&=XT+Y(U-V),\qquad B=2(H-1)L\,[(L-2)X+Y].
\end{align*}
\begin{theorem}\label{third}
$\partial_\rho\Delta_{L+4}\big|_{\rho=0}=2(1-m^2)\,m^L\,(Am^2-B)$, and $A>B>0$.
\end{theorem}
\begin{proof}
To first order in $\rho$ at most one copying step occurs. Copying along a pair of consecutive positions changes $\E\,w(G)$ only if both bonds belong to $G$, and then from $m^{|G|}$ to $m^{|G|-2}$. Hence $\partial_\rho\E w(G)|_0=m^{|G|-2}(1-m^2)\mu(G)$, where $\mu(G)$ is the sum, over pairs of bonds of $G$ adjacent in the direction of the mode, of the probability that they are consecutive in a chosen segment. Therefore $A=\sum_W(\mu_{\mathrm{tr}}-\mu_{\mathrm{ax}})(W)$ and $B=\sum_\beta(\mu_{\mathrm{tr}}-\mu_{\mathrm{ax}})(\beta)$.

In the transverse mode a cyclically adjacent pair in a row is consecutive in a chosen segment with probability $X$ (horizontal array) or $Y$ (vertical array). The number of horizontal such pairs in $W$ is $L$ minus the number of nonzero increments; summed over all walks it equals $T$, the three terms corresponding to the increment types (heights with range $r$ can be placed in $H-r$ ways). Two vertical bonds in adjacent columns lie between the same rows exactly when the two adjacent increments have opposite signs (an increment of size two counting on both levels); summed over walks this number is $U$. In the axial mode no two horizontal bonds of $W$ share a column, and consecutive vertical bonds occur only at an increment of size two. By exchangeability of the columns, the probabilities of the consecutive pairs of one vertical column, summed over all heights, equal $(b-1)N/L=Y(H-1)$; since every height occurs equally often, the total axial contribution is $VY$. A bump has $L-2$ horizontal adjacent pairs, one vertical pair and no axial pair.

For positivity write $A-B=X\,(T-2(H-1)L(L-2))+Y\,(U-V-2(H-1)L)$ and put $u=L-4\ge0$, $v=H-8\ge0$. Direct expansion gives
\begin{align*}
12\,(T-2(H-1)L(L-2))&=2112+4920u+3950u^2+1457u^3+262u^4+19u^5\\
&\quad+v\,(384+840u+654u^2+237u^3+42u^4+3u^5),\\
U-V-2(H-1)L&=56u+38u^2+6u^3+v\,(8+14u+7u^2+u^3).
\end{align*}
Both are nonnegative, the first is positive, and $X>0$.
\end{proof}
Consequently the first-order term changes sign at $m=\sqrt{B/A}$, that is at flip probability $p^*=(1-\sqrt{B/A})/2$ where $p=(1-m)/2$. For fixed $b$ and $H/L$ and $L\to\infty$ one has $X,Y\to(b-1)/b$ and $B/A\sim 8/L^3$, hence $\tfrac12-p^*\sim\sqrt2\,L^{-3/2}$.

\subsection{Finite correlation: a computer-assisted statement}
For $b=4$ and each geometry $(L,H)$ in the table below, $\Delta_{L+4}$ is a polynomial in $x=m^2$ and $\rho$ of the form $\rho(1-x)Q_{L,H}(x,\rho)$.
\begin{theorem}[computer-assisted]
For each geometry in the table there is $\rho_c$ in the stated interval such that $Q_{L,H}(\cdot,\rho)$ has exactly two roots in $(0,1)$ for $\rho<\rho_c$ and none for $\rho_c<\rho<1$.
\begin{center}
\begin{tabular}{ccc}
\toprule
$L$&$H$&interval containing $\rho_c$\\
\midrule
4&8&$[143726623/2^{28},\;574906493/2^{30}]\approx 0.5354234$\\
4&16&$[448285791/2^{30},\;14008931/2^{25}]\approx 0.4174987$\\
8&16&$[19825761/2^{26},\;317212177/2^{30}]\approx 0.2954269$\\
8&32&$[141026511/2^{29},\;282053023/2^{30}]\approx 0.2626823$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\noindent The exact coefficients of the polynomials are in the ancillary file \texttt{release\_bifurcation.json}. The script \texttt{verify\_bifurcation.py} recomputes resultants, endpoint polynomials, Sturm isolations and root counts from them. The script \texttt{check\_coefficients.py} rebuilds $\Delta_{L+4}$ independently from the model definition (sum over walks and bumps with exact selection probabilities) and compares it with the stored polynomials on a tensor grid of rational points larger than their degrees.

\section{Checks, scope and AI use}
\texttt{verify\_segments.py} checks the polynomial identities above and compares $A$ with a direct enumeration of walks, including odd $b$. The high-temperature expansion and boundary sectors are classical; for disorder correlated along one direction see McCoy and Wu \cite{MW}, and for the clean cylinder with periodic and antiperiodic conditions see \cite{G}. We are not aware of the present comparison in the literature, but we do not claim priority on the basis of an exhaustive search. The results are statements about finite lattices and low orders in $t$. The work, including derivations, code and text, was produced with substantial AI assistance; it has not been peer reviewed.

\end{document}